\documentclass[a4paper,USenglish]{lipics-v2021}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\hideLIPIcs
\nolinenumbers
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{brA}{HTML}{174F80}
\definecolor{brB}{HTML}{00796E}
\definecolor{brC}{HTML}{7653A5}
\definecolor{alt}{HTML}{BE421D}
\definecolor{binding}{HTML}{8F9CA2}
\definecolor{ink}{HTML}{26343E}
\definecolor{lower}{HTML}{CCD5DA}
\tikzset{upper/.style={line width=.76pt,line cap=round},
  shad/.style={alt,line width=1.15pt,dash pattern=on 3.1pt off 1.4pt,
               line cap=round}}
\newcommand{\keyline}[2]{\tikz[baseline=.5ex]\draw[upper,#1,line width=1.1pt]
  (0,.95ex)--(.45,.95ex);\enspace#2}
\newcommand{\diskpicture}[5]{%
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\fontsize{7.3}{8}\selectfont]
  \def\rad{2.73}
  \foreach \i in {0,...,32}{
    \coordinate (p\i) at ({90+\i*360/33}:\rad);
  }
  \coordinate (q) at ({90+7.5*360/33}:\rad);
  \draw[binding,line width=.45pt] (0,0) circle (\rad);
  \foreach \lo/\hi in {0/4,10/16,19/30}{
    \draw[line width=2.85pt,lower,line cap=round] (p\lo)
       arc ({90+\lo*360/33}:{90+\hi*360/33}:\rad);
  }
  \foreach \i/\j in {#2}{\draw[upper,brA] (p\i)--(p\j);}
  \foreach \i/\j in {#3}{\draw[upper,brB] (p\i)--(p\j);}
  \foreach \i/\j in {#4}{\draw[upper,brC] (p\i)--(p\j);}
  \draw[shad] (q)--(p#5);
  \foreach \i in {0,...,32}{
    \fill[ink] (p\i) circle (.76pt);
    \node[text=ink,inner sep=0pt] at ({90+\i*360/33}:3.03) {\i};
  }
  \foreach \i in {0,4,10,16,19,30}{
    \filldraw[fill=white,draw=ink,line width=.8pt] (p\i) circle (1.58pt);
    \node[inner sep=.3pt,fill=white,font=\sffamily\bfseries\fontsize{8}{8}\selectfont]
      at ({90+\i*360/33}:3.03) {\i};
  }
  \fill[alt] (q) circle (1.32pt);
  \node[text=alt,inner sep=.5pt,font=\small] at ({90+7.5*360/33}:3.35) {$q$};
  \node[font=\small\sffamily\bfseries,text=ink] at (0,-3.52) {#1};
\end{tikzpicture}}
\newcommand{\bothpages}{%
  \diskpicture{North page \(N\)}{16/22,5/3,24/14,18/20,7/31,29/9,11/27}%
    {23/15,17/21,6/2,25/13}{30/8,12/26,1/32,28/10}{30}%
  \hspace{3.2mm}%
  \diskpicture{South page \(S\)}{22/5,3/24,14/18,20/7,31/29,9/11,27/0}%
    {4/23,15/17,21/6,2/25,13/19}{8/12,26/1,32/28}{19}%
  \\[1.8mm]
  {\small\keyline{brA}{\(A\)}\qquad\keyline{brB}{\(B\)}\qquad\keyline{brC}{\(C\)}
  \qquad\keyline{shad}{new shadow \(\alpha\)}\qquad
  \tikz[baseline=.5ex]\draw[lower,line width=3pt](0,.95ex)--(.45,.95ex);
  \enspace lower arcs}%
}
\newcommand{\arch}[4]{%
  \draw[#1] (#2,0) arc[start angle=180,end angle={180-180*(#4)},
    x radius={(#3-#2)/2},y radius={(#3-#2)/2}];}
\newcommand{\pairpicture}{%
\begin{tikzpicture}[x=.423cm,y=.224cm,font=\sffamily\footnotesize]
  \draw[binding,line width=.55pt] (0,0)--(32,0);
  \foreach \a/\b in {0/4,10/16,19/30}{
     \draw[lower,line width=3.4pt,line cap=round] (\a,0)--(\b,0);}
  \foreach \a/\b in {15/23,17/21,2/6,13/25}{\arch{upper,brB}{\a}{\b}{1}}
  \foreach \a/\b in {4/23,15/17,6/21,2/25,13/19}{\arch{upper,brB}{\a}{\b}{-1}}
  \arch{shad}{7.5}{30}{1}
  \arch{shad}{7.5}{19}{-1}
  \foreach \x in {2,6,13,15,17,21,23,25}{\fill[brB] (\x,0) circle [radius=1.05pt];}
  \foreach \x in {0,4,10,16,19,30}{
     \filldraw[fill=white,draw=ink,line width=.8pt] (\x,0) circle [radius=1.55pt];}
  \fill[alt] (7.5,0) circle [radius=1.5pt];
  \draw[alt,line width=.85pt] (19,0) circle [radius=3pt];
  \node[below left=1.4pt] at (4,0) {4};
  \node[above right=1.8pt,text=alt] at (7.5,0) {\(q\)};
  \node[above=2.5pt,text=alt,font=\scriptsize] at (19,0) {\(\mathbf{19}\)};
  \node[below=1.5pt] at (30,0) {30};
  \node[anchor=west,text=ink] at (0,8.2) {\(N\)};
  \node[anchor=west,text=ink] at (0,-8.2) {\(S\)};
  \node[text=alt] at (26.2,10.4) {\(\alpha\)};
  \node[text=brB] at (24.3,-7.0) {\(\gamma\)};
  \node[text=ink] at (27.7,-2.3) {\(\beta\)};
\end{tikzpicture}}
\title{A Three-Bridge Counterexample to Musick's Stopping Criterion}
\titlerunning{A Three-Bridge Counterexample to Musick's Stopping Criterion}
\author{Anonymous}{Preprint}{}{}{}
\authorrunning{Anonymous}
\ccsdesc[500]{Theory of computation~Computational geometry}
\ccsdesc[300]{Theory of computation~Logic and verification}
\keywords{unknot recognition, bridge position, cancelling disks, formal verification}
\newcommand{\mus}{\cite{musick}}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\witness}{\texttt{+341042341541240-1423410424+51240542;012345}}
\newcommand{\lab}[1]{\mathsf{#1}}
\newcommand{\cc}[1]{\ifmmode\mathtt{#1}\else\texttt{#1}\fi}

\begin{document}
\hypersetup{pdfsubject={An explicit counterexample to Lemma 3.3 of arXiv:2609.06492v2},pdfauthor={Anonymous}}
\maketitle

\begin{abstract}
We give an 18-crossing diagram of the unknot on which an allowed run of Musick's
reduction stops with three bridges. The terminal presentation contradicts Lemma~3.3
of \arxivlink{2609.06492v2}. All grammar moves are blocked, yet changing the
choice of disk for one lower bridge exhibits a cancelling pair. The obstruction
and the pair can be checked directly from three lists of integers. We also give
a certificate of triviality using thirteen Reidemeister moves and a Lean~4
verification of the counterexample.
\end{abstract}

\section{The counterexample}\label{sec:example}
Musick~\cite[Lemma~3.3]{musick} asserts that a three-page bridge embedding with no
available grammatical move is locally minimal. The grammar fixes an equatorial
trace for each lower bridge. The same lower bridge can bound a disk with
a different trace on the splitting sphere. In our example that second
trace exposes a cancellation.

\begin{theorem}\label{thm:main}
The sentence
\begin{center}\normalfont\large\witness\end{center}
describes a three-bridge presentation with no available move of
\cite[Table~2 and Definition~7]{musick}. It admits a cancelling pair of bridge
disks. Its knot is trivial.
\end{theorem}

\noindent
Sections~\ref{sec:stuck} and~\ref{sec:pair} disprove the local-minimality
implication without identifying the knot. Section~\ref{sec:unknot} identifies
it independently. Section~\ref{sec:input} gives a run from an ordinary input.

\subparagraph*{Binding positions and labels.}
Mark positions \(0,\ldots,32\) eastward around the binding circle. The six terminal \emph{labels} \(\lab0,\ldots,\lab5\) occupy
\emph{positions} \(0,4,10,16,19,30\), respectively. Put a lower arc along
each of the intervals \([0,4]\), \([10,16]\), \([19,30]\) on page \(U\).
On the two other pages use the following paths. Join successive positions by chords.
Start on the page indicated and switch pages at every interior position.

\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
Path & First page & Positions in traversal order, including endpoints\\
\midrule
\(A\)& \(N\)& \(16,22,5,3,24,14,18,20,7,31,29,9,11,27,0\)\\
\(B\)& \(S\)& \(4,23,15,17,21,6,2,25,13,19\)\\
\(C\)& \(N\)& \(30,8,12,26,1,32,28,10\)\\
\bottomrule
\end{tabular}
\end{center}

Each position occurs once. The fifteen chords on each disk have disjoint
endpoints and no two interleave (Figure~\ref{fig:pages}). The terminal
cycle is \(16\to0\to4\to19\to30\to10\to16\), giving one component.
Replace each interior position by the label of the terminal immediately
preceding it. With signs \(+\) for \(N\) and \(-\) for \(S\), this gives the
displayed sentence. Of the 27 interior positions, exactly \(3+5+10=18\)
lie over lower arcs and yield crossings of the knot diagram.

\newpage
\begin{figure}[t]
\centering
\bothpages
\caption{The two disks have the same cyclic numbering. Open circles are terminals.
The gray boundary intervals indicate page \(U\). Ignore the dashed chords when
reading the knot. They give an alternative trace for one lower bridge disk.}
\label{fig:pages}
\end{figure}

\section{Why the grammar stops}\label{sec:stuck}
\subparagraph*{Normalization and quotient.}
No bridge word contains consecutive equal interior letters. The first and last
interior letters lie in neither gap adjacent to the corresponding endpoint.
This checks even the two-sided endpoint simplification of \cite[p.~14]{musick}.
All points in a gap already have one label. Different gaps are separated by
a terminal, so no further quotient changes the words.

\subparagraph*{Avoidance and closure.}
Each lower arc is crossed by \emph{both} incident bridges. For \([0,4]\) take
\(A\) at 3 and \(B\) at 2. For \([10,16]\) take \(C\) at 12 and \(A\) at 14.
For \([19,30]\) take \(B\) at 23 and \(C\) at 26. Each example is an
interior occurrence. Thus neither routing choice passes the avoidance test
and no lower arc is empty.

\subparagraph*{Loop snipping.}
Index each path from zero, including its endpoints. Snipping would keep
\(i,j\) with \(j-i\) odd and at least three, deleting the letters strictly
between them. By \cite[Definition~7]{musick}, at least one open equatorial
interval between the two occurrences must be clear. We allow the test to
ignore all terminals and all crossings of the path being shortened.

Fix a path \(P\). Cut the binding at the interior positions of the other
two paths. In each remaining interval record the indices of \(P\) in
binding order. Directly from the three lists, the only runs of length at
least two are
\[
 A\colon (3,2),\ (11,12),\ (6,7),\ (10,9)\qquad
 B\colon (2,3)\qquad C\colon (5,4).
\]
The run on \(C\) wraps from position 32 to 1.
The indices in each pair are consecutive along the path. Thus no pair
can enclose a nonempty deleted fragment. Section~\ref{sec:compression}
also checks the effect of allowing arbitrary order within each gap.

\newpage
\section{An explicit cancelling pair}\label{sec:pair}
Work in the radial model of \cite[Definitions~1--2]{musick}. Write
\(R=3/2\) for the radius of the bridge sphere \(\Sigma\). Draw the lower
arcs at radius 1 and the upper arcs at radius 2. Complete each arc to
\(\Sigma\) by radial segments at its ends. Regard a trace on \(\Sigma\)
as a set of unit directions. For an arc \(c\), put
\[
 F_{s,t}(c)=\{ru\mid u\in c,\ s\le r\le t\},\qquad S_t(c)=\{tu\mid u\in c\}.
\]
The radial strips from the arcs to \(\Sigma\) give three disjoint bridge
disks on each side. Both tangles are therefore trivial.

A bridge disk has one boundary arc on the knot and the other on \(\Sigma\).
Its interior misses both. Disks on opposite sides meeting only at one
common endpoint form a cancelling pair. This is the perturbation criterion
of Scharlemann and Tomova~\cite[Section~3]{st}. Undoing the perturbation
removes two punctures from \(\Sigma\) and reduces the bridge count by one.

\begin{figure}[h]
\centering
\pairpicture
\caption{The cut sphere, showing only the upper trace \(\gamma=B\) and the
new trace \(\alpha\). The lower bridge itself still follows \(\beta=[19,30]\)
at radius 1. The two disk traces meet precisely at 19.}
\label{fig:pair}
\end{figure}

\subparagraph*{Changing one disk.}
Let \(\beta\) be the equatorial interval \([19,30]\), and put \(q=7.5\)
strictly between positions 7 and 8. Use the two chords
\[
 \alpha=[19,q]_{S}\ \cup\ [q,30]_{N},\qquad \gamma=B.
\]
Here \(q\) is an auxiliary point of the disk, outside all three lower arcs.
The only common directions of \(\alpha\) and \(\beta\) are 19 and 30.
Figure~\ref{fig:pair} shows that \(\alpha\cap\gamma=\{19\}\).
Indeed the \(S\)-chords of \(B\) have endpoint pairs
\((4,23),(15,17),(6,21),(2,25),(13,19)\), and its \(N\)-chords have
\((15,23),(17,21),(2,6),(13,25)\). None interleaves the corresponding
chord of \(\alpha\).

Now take
\[
 D^-=F_{0,1}(\beta)\cup F_{0,R}(\alpha),\qquad D^+=F_{R,2}(\gamma).
\]
Each cone in \(D^-\) is a disk. Their intersection consists of the two
radii from the origin to the ends of \(S_1(\beta)\). Together these form a
single boundary arc of each disk. Gluing along that arc gives a disk
bounded by \(S_1(\beta)\), the terminal segments from 1 to \(R\), and
\(S_R(\alpha)\).
All directions of the other lower bridges avoid \(\alpha\cup\beta\).
Thus \(D^-\) is a bridge disk. The standard disk \(D^+\) lies outside
\(\Sigma\), so \(D^-\cap D^+=S_R(\alpha\cap\gamma)\) is the single
common endpoint at 19. By \cite[Lemma~3.1]{st} the bridge count drops
from three to two. This contradicts \cite[Lemma~3.3]{musick}.

\newpage
\section{A Reidemeister certificate for the unknot}\label{sec:unknot}
At binding position \(k\), write \(k\) for an overpass visit and \(-k\)
for an underpass visit. Start along \(A\) and
follow the component in Section~\ref{sec:example}. Within each upper path
retain just the interior positions in the three lower intervals. After each
path, list the next lower interval's visits as \(-k\) in order of increasing \(k\). This gives the cyclic word below, with one line per
upper path and its following lower arc.
\newcommand{\un}[1]{\mathord{-}#1}
\[
\begin{array}{@{}rl@{}}
 A&22,\ 3,\ 24,\ 14,\ 20,\ 29,\ 11,\ 27,\ -1,\ -2,\ -3\\[1mm]
 B&23,\ 15,\ 21,\ 2,\ 25,\ 13,\ -20,\ -21,\ -22,\ -23,\ -24,\ -25,\ -26,\ -27,\ -28,\ -29\\[1mm]
 C&12,\ 26,\ 1,\ 28,\ -11,\ -12,\ -13,\ -14,\ -15.
\end{array}
\]
The minus sign records the strand. Separately, let \(\epsilon_k\) be the sign
of the determinant of the ordered tangents (over, under), with east and
north giving the positive orientation. Every lower arc runs east, so
\(\epsilon_k=+1\) precisely when the upper path arrives from \(N\).
The positive crossings are \(2,3,13,14,15,20,21,22,26,27\).

\begin{table}[h]
\caption{Read each row in the current cyclic word. Each displayed pair is
adjacent in the order written. For R3 swap the entries within each pair. Erase the
listed pairs for R2 and R1. The last column counts remaining crossings.}
\label{tab:moves}
\centering
\renewcommand{\arraystretch}{1.03}
\begin{tabular}{@{}rclllcr@{}}
\toprule
Step&Move& \multicolumn{3}{c}{Oriented edges of the face}&Turn&Remaining\\
\midrule
1&R3&\((27,\un1)\)&\((\un{27},\un{28})\)&\((1,28)\)& \(+\)&18\\
2&R2&\((26,28)\)&\((\un{26},\un{28})\)&& \(+\)&16\\
3&R3&\((27,\un2)\)&\((2,25)\)&\((\un{25},\un{27})\)& \(-\)&16\\
4&R3&\((3,24)\)&\((\un3,23)\)&\((\un{23},\un{24})\)& \(+\)&16\\
5&R2&\((22,24)\)&\((\un{22},\un{24})\)&& \(+\)&14\\
6&R2&\((27,23)\)&\((\un{23},\un{27})\)&& \(-\)&12\\
7&R2&\((21,25)\)&\((\un{21},\un{25})\)&& \(+\)&10\\
8&R2&\((20,29)\)&\((\un{20},\un{29})\)&& \(+\)&8\\
9&R2&\((13,12)\)&\((\un{12},\un{13})\)&& \(-\)&6\\
10&R2&\((2,1)\)&\((\un1,\un2)\)&& \(-\)&4\\
11&R2&\((14,11)\)&\((\un{11},\un{14})\)&& \(-\)&2\\
12&R1&\((3,\un3)\)&&& \(-\)&1\\
13&R1&\((15,\un{15})\)&&& \(-\)&0\\
\bottomrule
\end{tabular}
\end{table}

\subparagraph*{Checking that the moves are geometric.}
Walk the first listed edge forward, then switch strands at each vertex to
follow the unique next edge of that polygon. Write \(d,d'\in\{1,-1\}\)
for the directions of the incoming and outgoing edges relative to the
knot orientation. At crossing \(k\) the turn has sign
\(dd'\epsilon_k\) on arrival along the over-strand and \(-dd'\epsilon_k\)
on arrival along the under-strand. Each corner gives the sign in the
table. For instance, step~1 runs from 27 to 1, then to 28, then back to
27, traversing the second listed edge backwards.

Equal turns place all unused half-edges on one side of each simple
polygon. Connectedness leaves the other side empty. Each R2 has one
high and one low strand, and each R3 has a high, a middle and a low
strand. After step~11 the word is \((3,-3,15,-15)\).
Two curls disappear, leaving a single crossingless circle. \hfill\(\square\)

\newpage
\section{A run from an 18-crossing input}\label{sec:input}
Use this planar diagram (PD) code in Musick's construction~\cite[Section~1.1]{musick}.
Read rows across and then down, starting at row 0. Each lists the ports
counterclockwise from the incoming underpass. Number arcs modulo 36
along Section~\ref{sec:unknot}'s traversal, with arc 0 just before the first visit to 22.
\[
\begin{array}{@{}lll@{}}
 (19,1,20,0)&(18,14,19,13)&(17,5,18,4)\\
 (35,13,0,12)&(34,4,35,3)&(33,17,34,16)\\
 (32,27,33,28)&(31,6,32,7)&(10,2,11,1)\\
 (9,15,10,14)&(8,29,9,30)&(26,5,27,6)\\
 (25,30,26,31)&(24,8,25,7)&(23,29,24,28)\\
 (22,15,23,16)&(21,2,22,3)&(20,11,21,12)
\end{array}
\]
The ancillary converter in v2 of \mus{} gives, up to rotation, the cyclic row order
\[
 10,9,8,1,3,0,17,16,15,14,13,7,6,5,4,2,11,12.
\]
Start the circle at the first terminal of row 10. Name the terminals in
order by the digits followed by the lowercase letters. Oriented along
the traversal of Section~\ref{sec:unknot}, the normalized words are
\begin{center}
\begin{tabular}{@{}l@{}}
\ttfamily +9a54esuwmk0-12-34-5c862gqv+u7-6a-bc-de-fg-hi-jk-lz-yx\\
\ttfamily -woi0ym-no-pq-rs+t8;0123456789abcdefghijklmnopqrstuvwxyz
\end{tabular}
\end{center}
Before normalization the first word was \cc{-99a54esuvvwmllk0} and
\cc{-woi0ym} was \cc{-woi0zzym}. The initial 62 points
come from ten triples and eight quadruples, as in \cite[Figure~2]{musick}.

\begin{table}[h]
\centering
\caption{Routing certificate. Use the terminal in the first row, keeping
names fixed as terminals disappear. Each route is oriented out of that
terminal. \(m\) counts crossings moved and \(L\) counts all remaining
positions after closure, starting from 55.}
\label{tab:route}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}l*{15}{c}@{}}
\toprule
Via&2&4&z&g&j&s&r&u&k&p&n&x&c&6&e\\
Route&\cc{-21}&\cc{-41}&\cc{-zl}&\cc{-gf}&\cc{-jk}&\cc{-sr}&\cc{+r8}&\cc{+u7}&\cc{-kf}&\cc{+p8}&\cc{+n8}&\cc{-xf}&\cc{-cb}&\cc{-6a}&\cc{-eb}\\
\(m\)&1&1&1&1&1&1&2&1&3&1&1&1&1&2&6\\
\(L\)&53&51&50&48&46&44&46&40&38&37&37&35&33&35&33\\
\bottomrule
\end{tabular}
\end{table}

\subparagraph*{Replaying one column.}
Use the word rules of \cite[Definitions~5--6 and Appendix~B]{musick}.
All routes are single chords. Let \(w\) be the west label of the
selected lower arc, \(x\to y\) the route and \(p\) the predecessor in the
current circle. Replace each interior \(w\) simultaneously by
\[
 \begin{cases}
 p(y)\ y\ p(x), &x=w,\\
 y\ p(y)\ x,   &x\ne w.
 \end{cases}
\]
Reverse this three-letter fragment if the incoming page differs from the
route page. For example, the first column uses \(w=x=\cc2\) and \(y=\cc1\),
so its forward fragment is \cc{011}. Cancel equal adjacent interior
pairs, then trim either gap beside an endpoint, flipping the sign on
each leading trim. Close the unique empty lower arc. Splice the incident
words, dropping both joined ends and inserting one turn exactly when
the pages differ. Merge freed gaps into the preceding gap and normalize
again. A reversed word flips sign exactly when its length is odd.

The surviving circle is \cc{0189ab}. The three words, up to reversal,
are \cc{+9a10a89a1ba18a0}, \cc{-1a89a10a8a}, and \cc{+b18a0ba8}.
Renaming the survivors in order gives Theorem~\ref{thm:main}.

\newpage
\section{Compression and verification}\label{sec:compression}

\subparagraph*{What if the test uses only gap names?}
The interval in Section~\ref{sec:stuck} uses individual occurrences.
This agrees with splitting a repeated vertex and taking an innermost
loop first in \cite[Lemma~5.2]{musick}. Looking only at names can conceal
a blocker. For example, positions 22 and 24 in \(A\) both carry label
\(\lab4\), but \(B\) crosses at 23. The putative shortcut from 22 to
24 on \(S\) interleaves the surviving \(B\)-chord \((4,23)\).

Even if we discard the empty-interval test entirely, none of the 67
positive even single-fragment deletions admits a valid expansion.
This includes the possibility of reordering all occurrences within
each gap, and of performing endpoint and double-letter simplifications
after the deletion. The following order test suffices.

\begin{enumerate}
\item Place terminals and gaps in alternating blocks numbered \(0,\ldots,11\).
An occurrence in an earlier block must precede one in a later block.
\item For two occurrences in one block, compare their partners on the
same page in cyclic order starting just after that block. Distinct
partner blocks force the reverse order at the original block, since
otherwise the chords alternate. If the partners share another block,
a forced order there similarly gives the reverse order here.
Use only deductions with both partners outside the original block.
\item Reject a word system as soon as four endpoints of two same-page
chords are forced to alternate. An unresolved comparison proves nothing.
\end{enumerate}
On the original words these comparisons determine the full 33-point order.
There are 42 cuts on \(A\), 16 on \(B\) and 9 on \(C\). Twenty allow
further normalization, giving 102 states with multiplicity when all
intermediate results are included. Each has an alternating pair certified
within five levels of order propagation. We also tested all 27 batches of
at least two nonoverlapping cuts sharing an unordered pair of blocks and
a page. All 310 outcomes, including partial normalizations, fail as well.

\subparagraph*{Reproducibility.}
The Lean~4 project checks the embedded circle and disks in
\(\mathbb R^3\), their intersections, the grammar guards and the signed
Reidemeister moves. With a common basepoint, orientation and crossing
names, the raw input, 16 stage boundaries and 15 diagrams just before
closure give identical signed Gauss words. No normalized stage admits a snip. Restricting endpoint trims to equal labels as in
\cite[Table~2]{musick} gives the same final sentence.
The Lean sources are separate from this manuscript. The main theorem
\cc{Unknot.not\_lemma\_3\_3} uses the cancelling-disk criterion.
The bridge decrease follows from \cite[Lemma~3.1]{st}.

\subparagraph*{Scope.}
The ancillary software supplies only the initialization.
One allowed run of the word rules ends at three bridges for an unknot.
This invalidates the use of Lemma~3.3 in \cite[Theorem~1]{musick} and gives a false negative
for the test in \cite[Corollary~1]{musick}. It leaves open whether another
choice strategy works and whether \(\mathrm{UNKNOT}\in\mathrm P\).

\end{document}